\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\conv}{\operatorname{conv}}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Regular polygons and disk packings]{Minimum convex hulls of regular polygon animals\\ and finite disk packings}
\begin{abstract}
We determine the minimum convex hull area and all minimizers of
$n$ edge-connected regular $k$-gons when $12\mid k$ and $n$ admits
a Wegner packing. These sizes have natural density $23/24$.
For fixed such $n$, the answer also holds with the appropriate
boundary correction for every sufficiently large multiple of six.
For the other residues we prove a strictly positive first-order
penalty when $n\ge3$, and eventual stabilization of the minimizing
step patterns modulo twelve. For every fixed $n$, including the
exceptional sizes, the polygon minimum tends to the unrestricted
disk minimum with error $O_n(1/k)$. This gives an equivalence
between the value question for exceptional disk packings and a
family of discrete polygon problems.
\end{abstract}
\maketitle

\section{The two minima}
The minimum problem in \cite[II.10]{K} asks how small the
convex hull of a connected arrangement of regular polygons can
be. We use the whole-side connectivity convention of
\cite{KK,K}. The cells have disjoint interiors and their graph
of shared whole sides is connected. We take the apothem to be
$1/2$ throughout, so the centres of neighbours are a unit apart.
Write
\[
 A_k=\tfrac k4\tan(\pi/k),\quad R_k=\tfrac12\sec(\pi/k),
 \quad D=\sqrt3/2,\quad b=\tfrac12-D/2 .
\]
Here $A_k$ and $R_k$ are the area and circumradius of one cell.
Let $H_k(n)$ be the minimum Euclidean area of the hull of $n$
cells. Divide by $A_k$ for the answer in cell areas. There are
only finitely many arrangements up to congruence, since one
can build along a spanning tree. We consider $k\ge 6$.

If $X$ is a set of $n$ points at mutual distances at least one,
put $P=\conv X$ and
\[
 f(X)=|P|+\tfrac12 p(P),\qquad F(n)=\min_X f(X).
\]
Here $p$ is Euclidean perimeter, counted twice along a segment.
The minimum hull area for disks of radius $1/2$ is $F(n)+\pi/4$.
The minimum exists by compactness after fixing one point, since
$p(P)$ bounds twice the diameter. We impose no connectivity
condition on $X$.

For $n\ge2$ set
\[
 h=\lceil\sqrt{12n-3}\rceil,\quad \lambda=h-3,\qquad
 E=h^2+3-12n .
\]
Call $n$ exceptional if $E=9^a(3s-1)$ for positive integers
$a,s$. Write $\epsilon(n)=1$ in this case and zero otherwise.
We recall precisely which results on disk packings are used.
In our normalization Wegner's inequality \cite{W,BR} is
\begin{equation}\label{weg}
 f(X)\ge D(n-1)+b\lambda .
\end{equation}
Equality means that $X$ triangulates its hull by equilateral
unit triangles and the perimeter is $\lambda$, with a unit-spaced
chain admitted in the degenerate case. Such sets are called
Wegner packings. More generally, the triangulation or chain
condition alone defines a Groemer packing. Its hull is a filled
triangular-lattice hexagon, possibly degenerate, and
\[
 |P|=D(n-1-p(P)/2).
\]
B\"or\"oczky and Ruzsa \cite[Theorems 1.2--1.4]{BR} give the
exceptional criterion above, the density $23/24$ of the
nonexceptional sizes, and a Groemer packing with perimeter at
most $\lambda+1$ for every $n$. Thus the least Groemer perimeter
is $L=\lambda+\epsilon(n)$. The first exceptional size is $121$.
We make no assumption that the disk minimum always comes from
a Groemer packing.

\begin{theorem}\label{exact}
Suppose $12\mid k$. For every $n\ge2$,
\begin{equation}\label{interval}
 A_k+D(n-1)+b\lambda\le H_k(n)\le A_k+D(n-1)+bL.
\end{equation}
The lower bound holds with equality precisely at nonexceptional
sizes. All minimizing arrangements at those sizes are obtained
by putting cells on the centres of a Wegner packing, aligning
one unit edge direction of the triangulation with a side normal
of the cell. For a chain use its own direction.
\end{theorem}

In particular, for each such $k$ the two leading terms are
$Dn+b\sqrt{12n}+O(1)$ in Euclidean area. The error bound in
\eqref{interval} is uniform in both parameters. For $n=7$, for
example, the centres are a unit regular hexagon and its centre,
and the answer is $A_k+6D+6b$. At $n=121$ the endpoints of
\eqref{interval} use $36$ and $37$ in the perimeter term.

\begin{theorem}\label{limit}
For each fixed $n\ge2$ and all $k$ tending to infinity,
\[
 0\le H_k(n)-\pi/4-F(n)=O_n(k^{-1}).
\]
For any given $n$, the following statements are equivalent.
\begin{enumerate}
\item A Groemer packing attains the disk minimum.
\item The upper bound in \eqref{interval} is exact for every
multiple of twelve.
\item It is exact for arbitrarily large multiples of twelve.
\end{enumerate}
\end{theorem}

This equivalence concerns the minimum value. The assertion
that \emph{every} disk minimizer is Groemer is stronger
\cite[Conjecture 1.5]{BR}. The final two sections study how
minimizers approach the disk limit. They also handle odd $k$,
where successive polygons reverse orientation.

\section{Transferring the disk inequality}
For even $k$ all cells are translates of a fixed polygon $K$,
since the opposite sides are parallel. Their hull is $P+K$.
The mixed area formula gives
\begin{equation}\label{mixed}
 |P+K|=|P|+A_k+\sum_e |e|h_K(\nu_e)
 \ \ge\ A_k+f(X),
\end{equation}
where $\nu_e$ is the outward unit normal to an edge of $P$ and
$h_K$ is the support function relative to the cell centre.
For a segment take both normals. Equality holds precisely when
each such normal is a side normal of $K$. For every $k$, the
inscribed disks give the weaker lower bound $\pi/4+f(X)$.

Suppose $6\mid k$. In a Groemer packing align one lattice
direction with a side normal. All six unit directions are then
side normals. Other lattice distances are at least $\sqrt3$,
greater than $2R_k$, so this gives a valid animal. Its area is
\begin{equation}\label{tri}
 A_k+D(n-1)+(\rho_k-D/2)p(P),\qquad
 \rho_k=\begin{cases}1/2&12\mid k,\\ R_k&k\equiv6\pmod{12}.
 \end{cases}
\end{equation}
Indeed the normals to the hull sides point respectively towards
side midpoints or vertices. Equations \eqref{weg}--\eqref{tri}
give Theorem~\ref{exact}, including necessity of the alignment
since some pair shares a whole side. For all multiples of six
they also give $H_k(n)=Dn+\Theta(\sqrt n)$ as $n\to\infty$,
uniformly in $k$.

\section{Why connectivity survives the disk limit}
Two issues intervene in passing from disks to polygons. Disk
packings are unrestricted, and even a connected configuration
can have cycles whose angles cannot be rounded independently.

\begin{lemma}\label{connected}
Some minimizer of $f$ has connected unit-distance graph.
\end{lemma}
\begin{proof}
Among minimizers maximize the number of contacts and then
minimize the number of centres on the boundary of $P$. A
collinear minimizer has no gaps by the perimeter formula.
Assume $P$ has interior.

Read the components represented on the boundary in cyclic
order, including points in the relative interiors of sides.
This is a noncrossing partition. Unit segments of distinct
components cannot cross, since endpoints nearest the crossing
would be at distance at most one. Two disjoint polygonal paths
in a convex disk cannot join alternating boundary points
(perturb their interiors slightly into the disk and apply the
Jordan curve theorem).

If at least two components occur there, at least two have all
their boundary points in a single consecutive block each.
Indeed, if a component has separated runs, the nonempty gaps
between its runs each contain entire blocks of other components.
Descending inside each of two gaps gives consecutive blocks.
If there are no separated runs the assertion is immediate.
One of the consecutive blocks has total exterior angle at most
$\pi$, counting zero at points internal to sides. All active
outer normals at its centres therefore lie in a closed semicircle.
Translate that component a small nonzero distance in a direction
having nonpositive scalar product with these normals. It stays
inside $P$ by the finitely many side inequalities, and creates
no overlap for a sufficiently small move. If the block contains
a vertex, that vertex is lost and the hull shrinks strictly.
Perimeter is monotone by the projection formula. Otherwise
the block is internal to one side and can be moved strictly
inward, contrary to the secondary choice.

It remains to exclude a single boundary component with others
inside. All extreme points then belong to this component.
Translate an interior component in any direction until it meets
another component or reaches the boundary. In the latter case
it can meet only one open side. Indeed contacts with two
different open sides would alternate with two vertices of the
boundary component, contradicting noncrossing. Now translate
parallel to that side, keeping at least one centre on it.
Before a centre can reach a vertex or another side a new contact
must occur, by the same argument. The motion is bounded, and
the hull is unchanged throughout. This contradicts the maximum
number of contacts.
\end{proof}

\begin{lemma}\label{open}
Let $X$ have connected unit-distance graph. There are a spanning
tree $T$ of this graph and constants $c,C>0$ such that, for all
sufficiently small $t>0$, one can displace the centres by at most
$Ct$ keeping the edges of $T$ unit and making every other
distance at least $1+ct$.
\end{lemma}
\begin{proof}
Induct on the number of centres, starting with one or two.
At a cut vertex apply induction separately to each component
together with the vertex. Translate the resulting configurations
to restore that vertex. Distances between different pieces away
from the vertex had fixed positive slack, and the trees join
to a tree.

Otherwise take an exposed vertex $v$ of the centre hull. Its
deletion leaves a connected graph. For the neighbours $w$ of
$v$, all the vectors $v-w$ lie in an open semicircle. Take an
extreme one $u=v-a$ such that the counterclockwise quarter-turn
$Ju$ has positive scalar product with all the others. Keep the
contact with $a$ by replacing $u$ by
\[
 u(t)=\frac{(1-t^2)u+2tJu}{1+t^2}.
\]
This has unit length. For every other neighbour $w$ the projection
of $u(t)-u$ on $v-w$ is at least $dt/2$ for small $t$, where
$d>0$ is the minimum of $(Ju)\cdot(v-w)$. Indeed the numerator
is at least $2td-2t^2$. Thus the corresponding distances open
linearly. Apply induction to the remaining points with parameter
$\delta t$, anchoring $a$ by a translation. Choose the fixed
$\delta>0$ small enough that each of their displacements is
at most $dt/4$. All old noncontacts stay strictly separated,
and adjoining $va$ to the inductive tree proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{limit}]
Choose a connected minimizer and use Lemma~\ref{open} with
$t=M/k$. Starting at the root, round each step to the nearest
side normal of the parent cell and place the child across that
side. This is possible also for odd $k$, since the orientation
of the child is then prescribed before rounding its own steps.
The rounding error is at most $(n-1)\pi/k$ per centre.
Choose $cM>2(n-1)\pi+1$. Non-tree distances then exceed
$2R_k=1+O(k^{-2})$ for large $k$. The hull lies in the
disk hull enlarged by a disk of radius $O_n(1/k)$. Steiner's
formula gives the upper estimate, and the inscribed disks give
the lower one.

If $F(n)=D(n-1)+bL$, the even-cell lower bound \eqref{mixed}
forces equality at the upper endpoint of \eqref{interval}.
Conversely along any unbounded sequence of equalities,
$A_k\to\pi/4$ and the convergence just proved force this
value of $F(n)$.
\end{proof}

\section{Rigidity at a Wegner packing}
Assume henceforth that $n\ge3$ is nonexceptional. Every disk
minimizer has a triangulation. Indeed a chain would require
$2(n-1)=\lambda$, which fails for $n\ge3$.
There are only finitely many labelled Wegner packings modulo
isometries since they are connected subsets of a fixed unit
triangular lattice after alignment.

\begin{lemma}\label{growth}
Let $Y$ be such a packing with one ordered unit edge fixed at
$(0,0),(1,0)$. For feasible $X$ with this same edge fixed and
$t=\max_i |x_i-y_i|$ sufficiently small,
\[
 f(X)-f(Y)\ge c_Y t
\]
for some $c_Y>0$.
\end{lemma}
\begin{proof}
Otherwise take $t\downarrow0$ along a violating sequence with
quotient tending to zero. Pass to a subsequence with
$(x_i-y_i)/t\to v_i$. The maximum speed is one. For every
triangulation edge $ij$ the length derivative
$\ell_{ij}=(y_i-y_j)\cdot(v_i-v_j)$ is nonnegative by feasibility.
In a unit equilateral triangle the derivative of area is the
sum of the three length derivatives divided by $2\sqrt3$,
by differentiating Heron's formula. The perturbed triangulation
still embeds for small perturbations, since disjoint closed
simplices stay apart and the cyclic orders and triangle
orientations persist. Its area is a lower bound on the hull area.

Join just the original extreme vertices in order at their new
positions. The resulting polygon remains convex. Each side
length derivative is the sum of the derivatives along the old
straight chain of unit edges by telescoping projections.
Consequently the perimeter of the new hull cannot have negative
first variation. The area bound now forces every $\ell_{ij}=0$.
A triangle with two fixed vertices and all three length
derivatives zero has zero velocity at its third vertex.
Propagation across the triangulation from the fixed edge
contradicts the maximum speed one.
\end{proof}

\begin{theorem}\label{six}
For fixed nonexceptional $n$ and every sufficiently large
$k$ divisible by six,
\[
 H_k(n)=A_k+D(n-1)+(\rho_k-D/2)\lambda .
\]
The minimizing arrangements are exactly the aligned Wegner
packings. For $6\nmid k$ and $n\ge3$,
\[
 H_k(n)-\pi/4-F(n)=\Theta_n(k^{-1}).
\]
\end{theorem}
\begin{proof}
The case $n=2$ of the first assertion is immediate. Normalize
an ordered edge of a spanning tree to the indicated fixed edge.
Along any sequence of minimizing animals with $k\to\infty$,
take a subsequence with fixed labelled tree and converging
centres. By Theorem~\ref{limit} the limit is a Wegner packing
$Y$, and every tree edge is a lattice unit edge. Lemma~\ref{growth}
gives $t=O_n(1/k)$, uniformly by finiteness and compactness.

When $6\mid k$, the aligned competitor \eqref{tri} has area
$\pi/4+F(n)+O_n(1/k^2)$, hence $t=O_n(1/k^2)$. But every step
direction and its limiting direction belong to the same grid
of spacing $2\pi/k$. They must coincide for large $k$.
The tree determines every centre.

When $6\nmid k$ there must be two incident noncollinear tree
edges in the limit, since otherwise the tree is collinear.
The angle between their outgoing directions is $60^\circ$
or $120^\circ$. Both directions at that cell must be side
normals, so the angle is an integer multiple of $2\pi/k$.
Its distance from the required limit is at least $2\pi/(6k)$
unless the angle is $120^\circ$ and $3\mid k$.
For odd multiples of three we address this possibility below.
If $k$ is odd and divisible by three, suppose every pair of
incident limiting tree directions makes a $120^\circ$ angle.
Colour the triangular lattice by $i+2j\bmod 3$ in the basis of
directions $0^\circ,60^\circ$. Steps $120^\circ$ apart have the
same colour increment, either $1$ or $-1$. All outgoing tree
steps at a vertex therefore have the same increment and it
reverses across each edge. Only two colours could occur in
the whole tree, whereas an elementary triangle uses all three.
A straight pair at a vertex also suffices for the angle bound
when $k$ is odd, since $\pi$ is then off the grid by $\pi/k$.
Thus in every residue some pair forces $t\gg 1/k$, proving the
lower bound by Lemma~\ref{growth}. The upper bound is
Theorem~\ref{limit}.
\end{proof}

\section{Eventual step patterns}
For fixed $n$ the last argument restricts the search for all
large $k$ to a bounded number of patterns. We specify the sense
in which even the winners stabilize.

\begin{theorem}
Fix a nonexceptional $n\ge3$ and a residue of $k$ modulo twelve.
After normalizing a rooted ordered tree edge as above, the
minimizers for all sufficiently large $k$ in that residue are
given by a fixed finite list of labelled trees with each directed
step of the form
\begin{equation}\label{pattern}
  j\pi/3+q\pi/k,\qquad j\in\mathbb Z,\quad q\in\tfrac13\mathbb Z .
\end{equation}
The minimum area is a real analytic function of $1/k$ near
zero on this progression. In particular the positive penalty
in Theorem~\ref{six} has a limiting coefficient on each of the
indicated progressions.
\end{theorem}
\begin{proof}
Write $z=1/k$. By Lemma~\ref{growth} every minimizing step is
within $O_n(z)$ of a lattice direction. All steps are multiples
of $\pi/k$ since reversing an incoming side normal changes
the angle by $\pi$. This gives \eqref{pattern} with bounded
$q$. Which steps belong to the available side normals depends
only on the residue and the depth in the rooted tree, since
at each depth the normals have indices of fixed parity in units
of $\pi/k$. The centre coordinates in each pattern are analytic
in $z$.

Consider feasibility first. Only limiting unit pairs need
checking. By the separating axis theorem it suffices to test
side normals of either cell, directed from the first to the
second (negate the normals of the second). Along each of the
two grids the sum of the opposing support values is constant,
a sum of two terms from $\{1/2,R_k\}$. Only the best projection
on each grid matters. The pair direction differs by $O_n(z)$
from a multiple of $\pi/3$, so all candidate nearest normals
have bounded offsets as in \eqref{pattern}. This is a fixed
finite set on our progression. Each comparison is analytic,
hence eventually constant in sign, allowing identically zero
differences.

It remains to handle a hull with a growing number of cell
vertices. Place angular windows of half-width $Bz$ about the
outer normals of the limiting centre hull, where $B$ is a
sufficiently large fixed constant. Outside these windows a
unique limiting extreme centre wins the support comparison
and continues to win for the perturbed cells. Indeed the
projection gap against any competing centre is bounded below
by a positive constant times the distance to the nearest
sector endpoint, by linear vanishing there when tied. The
centre perturbations cost $O_n(z)$ and the cell supports differ
by $O(z^2)$. This proves the assertion upon increasing $B$.

Each window centre is a multiple of $\pi/6$. Only boundedly
many vertices per cell can support in that window, because
a supporting vertex radius lies within $\pi z$ of its normal.
Their offsets in units of $\pi z$ from the window centre are
fixed on the progression, since the vertex indices have fixed
parity and $k$ is fixed modulo twelve. Choose $B$ avoiding
grid ties at the endpoints. The exposed chain in each window
is eventually fixed as a list of these vertex labels, up to
coincident points. Indeed take the convex hull of these finitely
many candidate vertices. Its cyclic list is determined by signs
of coordinate differences and oriented triangle areas. The
start and end supports are determined by the two window endpoint
directions. All these tests are analytic in $z$. This local
hull has precisely the required supports throughout the window.

Between windows the chain consists of consecutive vertices of
one cell. Its first and last vertices are analytic as above,
and its number of steps is affine in $k$ on the progression,
by subtracting the angular indices of the endpoints. For
a chain $x+u_0,\ldots,x+u_m$ about centre $x$, twice its
signed area contribution in the shoelace sum is
\[
 \det(x,u_m-u_0)+mR_k^2\sin(2\pi z).
\]
The apparent pole from $m=O(1/z)$ is removable. Adding the
finite window contributions therefore gives a real analytic
germ for each feasible pattern. Pairwise differences are
identically zero or have fixed sign for all small positive
$z$. This proves stabilization, without an effective threshold
for its onset.
\end{proof}

\section{Small values and the exceptional case}
For a check on normalization take $k=12$, so that
$A_{12}=3(2-\sqrt3)$. The table gives the perimeter parameter
and the minimum in cell areas, rounded to four decimals.
\[
\begin{array}{c|rrrrrr}
 n&2&3&4&5&6&7\\\hline
 \lambda&2&3&4&5&6&6\\
 H_{12}(n)/A_{12}&2.2440&3.4047&4.5654&5.7261&6.8868&7.9641
\end{array}
\]
The two different minimizing shapes at six cells can be seen
directly. One is the full triangular array of side two, and the
other is a parallelogram of lattice sides one and two meeting
at $60^\circ$, with all six lattice points included. Both have
perimeter six and triangulate into unit triangles.

For exceptional $n$ the interval \eqref{interval} has length
$b$. Even deciding whether its upper endpoint is attained for
arbitrarily large multiples of twelve would decide the disk
value at that size. The argument for stabilization uses the
triangulation of every limiting minimizer and does not assume
this property at exceptional sizes.

\medskip
\noindent\textit{Formal verification.}
The companion file \texttt{Item21Wegner.lean} checks the local
rotation and opening estimates, the projection and rounding
bounds, the algebraic transfer and converse, and the equilateral
area derivative identity and a strict gain estimate.
The geometric and compactness arguments and the cited disk
theorems are outside this formalization.

\end{document}